\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Op}{\operatorname{Op}}

\title[Endomorphisms of $A_2$ from Legendrian curves]{Non-surjective endomorphisms of the second
Weyl algebra from rational Legendrian curves: quantization and existence}
\author{Akihiro Maeda}
\email{5124053z@g.hit-u.ac.jp}
\date{19 December 2026; revised 21 December 2026 (version 1.1)}

\begin{document}

\begin{abstract}
Let $K$ be a field of characteristic zero. Petkov \cite{Pe} gave an injective, non-surjective
endomorphism of the second Weyl algebra $A_2(K)$ whose four images have order two, and stated
that it arises from a cuspidal rational Legendrian curve. We work out a construction of this
kind with two integer parameters $n$ and $j$. To a polynomial Legendrian immersion
$\gamma\colon\mathbb A^1\to K^4$ and a polynomial $m$ we attach the family of polynomials
$f_y(c)=\omega(\gamma(c),y)-m(c)$, $y\in K^4$, and the variety of triples $(y,c,x)$ with
$f_y(c)=0$ and $x^nf_y'(c)=1$. We prove three statements. (A) If this variety has Darboux
coordinates $(x,q,p,z)$ with $c=x^jq+1/x+R(x)$ in which $y$ is polynomial, then $y$ lifts to four
elements of $A_2(K)$ with the same constant commutators; the lift is explicit: the part
that is quadratic in the momenta, which is $A$ times the square of one linear form in $p,z$, is
written in divergence form, the linear part is
symmetrized, and the scalar $\kappa_{n,j}\,x^{2j+2}A$ with
$\kappa_{n,j}=\frac14\bigl(3n^2+(n+1-j)(5n+1-j)\bigr)$ is added. (B) For $n\ge2$ the resulting
endomorphism is not surjective. (C) Such coordinates exist whenever the functions
$\omega(\gamma(c),y)$ have degrees $n+2$, $n-j$ and two degrees below $n-j$, and $m$ has degree
$n+1$ (with a normalization of leading coefficients); the two lower degrees are then $d_0$ and
$d_0+j+2$. Consequently there is an endomorphism of this kind for every $j\ge0$ and
$n\ge2j+3$; the example of \cite{Pe} has $n=4$, $j=0$ and $\kappa_{4,0}=153/4$, and for it the
form of the quantization, including this constant, is given in \cite{Pe}. Conversely, if the
two highest degrees differ by one, so that the curve has no cusp at infinity, there are no Darboux
coordinates of this kind (a converse within the construction). For nine curves
with $3\le n\le7$ the commutation relations were checked by exact computation. All proofs are
written proofs; none is formalized.
\end{abstract}

\maketitle

\section{Introduction}
The Dixmier conjecture for the $n$-th Weyl algebra $A_n(K)$ says that every endomorphism is an
automorphism. For $A_2$ counterexamples were given by Kiselev \cite{Ki}, by Petkov \cite{Pe},
and, building on \cite{Ki}, in \cite{M1}. The endomorphism of \cite{Pe} is of a different kind
from those of \cite{Ki,M1}: all four images are differential operators of order two. The paper
\cite{Pe} gives the operators explicitly, verifies them in Lean, proves non-surjectivity by an
involution that is conjugated by a gauge factor, and says that the family arises from
contracted cuspidal rational Legendrian curves; it does not describe the construction.

This note gives a construction of that kind, depending on two integers $n$ and $j$, and proves
that it works for every $j\ge0$ and $n\ge2j+3$. The ideas that the source is a Legendrian curve and that non-surjectivity comes from a
gauge-conjugated symmetry $x\mapsto-x$ are due to Petkov. So is the form of the quantization for
his example \cite[(7)--(12)]{Pe}: the part quadratic in the momenta is $q_0$ times the square of
$x^2p+z$ and is written in divergence form, the linear part is symmetrized, and the scalar
$\frac{153}{4}x^2q_0$ is added. What is added here is: the explicit
description of the classical map by the roots of a family of polynomials (\S\ref{sec:frame});
the quantization formula for all $(n,j)$, with the constant $\kappa_{n,j}$ of the scalar
correction ($\kappa_{n,0}=(2n+1)(4n+1)/4$, and $\kappa_{4,0}=153/4$ is Petkov's constant), and its
derivation from the frame map, which explains the formula (Theorem~\ref{thm:A});
non-surjectivity for all $n\ge2$ by the deck transformation of order $n$, of which Petkov's
involution is the square when $n=4$ (Theorem~\ref{thm:B}); an existence theorem that replaces
the solution of a system of equations by a statement about one divisor at infinity
(Theorem~\ref{thm:C}); and the converse statement that without a cusp at infinity there are no
such coordinates (Proposition~\ref{prop:cusp}), which is why the curve must be cuspidal in this construction. We do not know
whether Petkov has the same construction; we have not found it in his paper or in the
repository accompanying it.

\subsection*{Conventions}
$K$ is a field of characteristic zero. $A_2=K\langle x,q,\partial_x,\partial_q\rangle$. On
$\mathbb A^4$ with coordinates $(x,q,p,z)$ the Poisson bracket is
$\{F,G\}=F_pG_x-F_xG_p+F_zG_q-F_qG_z$, so that $\{p,x\}=\{z,q\}=1$; the symbol of $\partial_x$ is
$p$ and that of $\partial_q$ is $z$. For a symbol $F=\sum a_{rs}(x,q)p^rz^s$, $\Op(F)$ is the Weyl
quantization: $\Op(a\,p^rz^s)=2^{-r-s}\sum_{k,l}\binom rk\binom sl\partial_x^k\partial_q^l\,a\,
\partial_x^{r-k}\partial_q^{s-l}$. The letter $j$ denotes a fixed integer parameter from
\S\ref{sec:frame} on; indices of components are written $i,i'$.

\subsection*{Status}
The proofs below were written in one day and have been read three times by independent readers
that are themselves AI systems (the errors they found are corrected); no human expert has read
them. The commutation relations of the
examples of \S\ref{sec:examples} were checked by exact rational arithmetic; non-surjectivity was
checked directly only for the example with $n=3$, $j=0$. Proposition~\ref{prop:cusp} was added
in version 1.1; its argument has been read once by an independent reader of the same kind (in a version
with $N=n+2$; the general $N$ changes only notation), and its key residue formula was checked by
exact computation on random examples.

\section{The frame map}\label{sec:frame}
Let $\omega$ be a nondegenerate alternating form on $K^4$ and
$\gamma\colon\mathbb A^1\to K^4$ a polynomial curve with
\begin{equation}\label{eq:leg}
  \omega(\gamma,\gamma')=0 .
\end{equation}
Then $\omega(\gamma,\gamma'')=0$. Put $\Lambda=\omega(\gamma',\gamma'')$ and assume
$\Lambda\ne0$. We assume throughout that $\gamma$ is an immersion in the following sense:
\begin{equation}\label{eq:C2}
  \gamma(c)\wedge\gamma'(c)\ne0\quad\text{for all }c\in\overline K. \tag{C2}
\end{equation}
Let $m\in K[c]$. For $y\in K^4$ put $f_y(c)=\omega(\gamma(c),y)-m(c)$.

By \eqref{eq:C2} the $2\times2$ minors of the matrix with rows $\gamma,\gamma'$ generate the unit
ideal of $K[c]$, so the $K[c]$-linear map $K[c]^4\to K[c]^2$,
$v\mapsto(\omega(\gamma,v),\omega(\gamma',v))$, is surjective. Choose $y_*,E\in K[c]^4$ with
\[
  \omega(\gamma,y_*)=m,\quad\omega(\gamma',y_*)=m',\qquad \omega(\gamma,E)=0,\quad\omega(\gamma',E)=1 .
\]
The kernel of that map has rank two and contains $\gamma$ and $\gamma'$; by \eqref{eq:C2} the
submodule spanned by $\gamma,\gamma'$ is saturated, so it is the whole kernel. Hence every pair $(c,y)$ with $f_y(c)=0$ is uniquely
\begin{equation}\label{eq:param}
  y=y_*(c)+\tau E(c)+a\,\gamma'(c)+b\,\gamma(c),\qquad \tau=f_y'(c),
\end{equation}
and $M^\circ=\{(c,y):f_y(c)=0\}\cong\mathbb A^4$ with coordinates $(c,\tau,a,b)$. The projection
$M^\circ\to\mathbb A^4_y$ is \'etale exactly where $\tau\ne0$.

\begin{lemma}\label{lem:darboux}
Put $\rho_0=\omega(y_*',\gamma')$, $\rho_1=\omega(E',\gamma')$, $\rho_2=\omega(y_*',E)$,
$\rho_3=\omega(E',E)$, all in $K[c]$, and
\[
  \Pi=\tau b+(\rho_0+\tau\rho_1)a-\tfrac12\Lambda a^2+\rho_2\tau+\tfrac12\rho_3\tau^2 .
\]
Then the pull-back of $\omega$ to $M^\circ$ is $da\wedge d\tau+dc\wedge d\Pi$.
\end{lemma}
\begin{proof}
With $Y=y_*'+\tau E'+a\gamma''+b\gamma'$ we have $dy=Y\,dc+E\,d\tau+\gamma'\,da+\gamma\,db$. The
relations $\omega(E,\gamma')=-1$, $\omega(E,\gamma)=\omega(\gamma',\gamma)=0$ give the terms
$-d\tau\wedge da$ and no terms $d\tau\wedge db$, $da\wedge db$. Differentiating
$\omega(y_*,\gamma)=-m$, $\omega(E,\gamma)=0$ and $\omega(\gamma',E)=1$ gives
$\omega(y_*',\gamma)=0$, $\omega(E',\gamma)=1$ and $\omega(\gamma'',E)=\rho_1$. Hence
$\omega(Y,\gamma)=\tau$, $\omega(Y,\gamma')=\rho_0+\tau\rho_1-a\Lambda$ and
$\omega(Y,E)=\rho_2+\tau\rho_3+a\rho_1+b$, and the pull-back is
\[
  da\wedge d\tau+dc\wedge\bigl(\tau\,db+(\rho_0+\tau\rho_1-a\Lambda)\,da+(\rho_2+\tau\rho_3+a\rho_1+b)\,d\tau\bigr)
  =da\wedge d\tau+dc\wedge d\Pi .\qedhere
\]
\end{proof}

Solving for $b$, the map \eqref{eq:param} reads, in the coordinates $(\tau,c,a,\Pi)$ on
$\{\tau\ne0\}$,
\begin{equation}\label{eq:Psi}
  y=Y_0(\tau,c)+a\,Y_1(\tau,c)+\frac{\gamma}{\tau}\,\Pi+\frac{\Lambda\gamma}{2\tau}\,a^2,\qquad
  Y_1=\gamma'-\Bigl(\frac{\rho_0}{\tau}+\rho_1\Bigr)\gamma ,
\end{equation}
with $Y_0=y_*+\tau E-(\rho_2+\tfrac12\rho_3\tau)\gamma\in K[\tau,c]^4$. It is polynomial in $c$,
Laurent in $\tau$, linear in $\Pi$ and quadratic in $a$.

Fix integers $n\ge1$, $j\ge0$ and a polynomial $R\in K[x]$ of degree less than $j$ ($R=0$ if
$j=0$). Let $X^\circ$ be the cyclic cover $x^n=\tau^{-1}$ of $\{\tau\ne0\}\subset M^\circ$; thus
$\mathcal O(X^\circ)=K[x^{\pm1},c,a,b]$, and $\Phi\colon X^\circ\to\mathbb A^4_y$ is \'etale. Put
\begin{equation}\label{eq:ref}
  q=x^{-j}\Bigl(c-\frac1x-R(x)\Bigr),\qquad z_0=-x^j\Pi,\qquad p_0=-n\,x^{-n-1}a-c_x\Pi ,
\end{equation}
where $c=x^jq+1/x+R(x)$ and $c_x=jx^{j-1}q-x^{-2}+R'(x)$. Since
$a\,d\tau-\Pi\,dc=p_0\,dx+z_0\,dq$, Lemma~\ref{lem:darboux} gives
$\Phi^*\omega=dp_0\wedge dx+dz_0\wedge dq$, and
$\mathcal O(X^\circ)=K[x^{\pm1},q,p_0,z_0]$. In these coordinates
\begin{equation}\label{eq:V}
  a=-\frac{x^{n-j-1}}{n}\,(x^{j+2}p_0+w\,z_0),\qquad w=-x^2c_x=1-jx^{j+1}q-x^2R'(x)\in K[x,q].
\end{equation}
For a pair of momenta $(p,z)$ we write $V=x^{j+2}p+wz$, and
$\mathcal V=x^{j+2}\partial_x+w\,\partial_q$; for $j=0$ these are $x^2p+z$ and
$x^2\partial_x+\partial_q$.

\begin{definition}\label{def:H}
We say that $(\gamma,m,n,j,R)$ satisfies \emph{(H)} if there are $\eta_1,\eta_2\in K[x^{\pm1},q]$
with $\partial_q\eta_1=\partial_x\eta_2$ such that, with $p=p_0+\eta_1$ and $z=z_0+\eta_2$, the
four components of $y$ lie in $K[x,q,p,z]$.
\end{definition}
Under (H), $(x,q,p,z)$ are Darboux coordinates, $\Phi=(y_i)$ is a polynomial map of
$\mathbb A^4$ with constant Poisson brackets, and by \eqref{eq:Psi} and \eqref{eq:V}
\begin{equation}\label{eq:shape}
  \Phi=A\,V^2+L^1p+L^2z+C,\qquad A=\frac{x^{3n-2-2j}\Lambda(c)\gamma(c)}{2n^2},
\end{equation}
with $A,L^1,L^2,C\in K[x,q]^4$.

\section{Quantization}
\begin{proposition}\label{prop:frameq}
In the ring $\mathcal D$ of differential operators of $K[\tau^{\pm1},c]$ put
\[
  \widehat Y=\partial_\tau\frac{\Lambda\gamma}{2\tau}\partial_\tau
  +\tfrac12\bigl(Y_1\partial_\tau+\partial_\tau Y_1\bigr)-\frac{\gamma}{\tau}\,\partial_c
  -\frac{\gamma'}{2\tau}+Y_0+\frac{3\Lambda\gamma}{8\tau^3}\ \in\mathcal D^4 .
\]
Then $[\widehat Y_i,\widehat Y_{i'}]=\{y_i,y_{i'}\}$ for all $i,i'$, where the right side is the
(constant) Poisson bracket of the coordinate functions of $K^4$ with respect to $\omega$.
\end{proposition}
\begin{proof}
Use the canonical coordinates $(\tau,c;\xi_\tau,\xi_c)=(\tau,c;a,-\Pi)$; by
Lemma~\ref{lem:darboux} they are Darboux coordinates and $y$ is given by \eqref{eq:Psi}. The
Weyl quantization of $y$ in these coordinates is $\widehat Y-\Lambda\gamma/(8\tau^3)$, because
$\Op(e\,\xi^2)=\partial e\,\partial+e''/4$ for a function $e$ and
$\partial_\tau^2(\Lambda\gamma/(2\tau))/4=\Lambda\gamma/(4\tau^3)$. For symbols $F,G$ of degree at
most two in $\xi$ the commutator of the Weyl quantizations has symbol
$\{F,G\}+\frac1{24}P_3(F,G)$, where $P_3$ is the third power of the bidifferential operator
$\partial_\xi\otimes\partial_u-\partial_u\otimes\partial_\xi$ ($u=(\tau,c)$); only
\[
  P_3(F,G)=-3\,F_{\xi_\lambda\xi_\mu u_\nu}G_{u_\lambda u_\mu\xi_\nu}
           +3\,F_{\xi_\lambda u_\mu u_\nu}G_{u_\lambda\xi_\mu\xi_\nu}
\]
can be nonzero. For $y$ the only second derivative in $\xi$ is
$y_{\xi_\tau\xi_\tau}=\Lambda\gamma/\tau$. The terms with $u_\nu=\tau$ are symmetric in
$(i,i')$ (they are multiples of $\gamma_i\gamma_{i'}$) and cancel between the two sums. The terms
with $u_\nu=c$ use $\partial_\tau^2\partial_{\xi_c}y=-2\gamma/\tau^3$ and give
\[
  P_3(y_i,y_{i'})=\frac{6\Lambda}{\tau^4}\,(\gamma_i'\gamma_{i'}-\gamma_i\gamma_{i'}') .
\]
For $\delta=e(\tau,c)\gamma(c)$ one finds
$\{\delta_i,y_{i'}\}+\{y_i,\delta_{i'}\}=(e_\tau+e/\tau)(\gamma_i'\gamma_{i'}-\gamma_i\gamma_{i'}')$,
while $P_3(\delta,y)=0$ and $\{\delta_i,\delta_{i'}\}=0$. With $e=\Lambda/(8\tau^3)$,
$e_\tau+e/\tau=-\Lambda/(4\tau^4)$, which cancels $P_3/24$.
\end{proof}

For a closed $1$-form $\varphi=\varphi_1dx+\varphi_2dq$ with coefficients in $K[x^{\pm1},q]$
let $T_\varphi$ be the automorphism of $A_2[x^{-1}]$ that fixes $x,q$ and sends
$\partial_x\mapsto\partial_x+\varphi_1$, $\partial_q\mapsto\partial_q+\varphi_2$. The ring
$\mathcal D$ is a subring of $A_2[x^{-1}]$ via $\tau=x^{-n}$, $c=x^jq+1/x+R(x)$,
$\partial_c=x^{-j}\partial_q$, $\partial_\tau=-x^{n-j-1}\mathcal V/n$ (note $\mathcal V(c)=0$).

\begin{theorem}[Quantization]\label{thm:A}
Assume \textup{(H)} and write $\Phi$ as in \eqref{eq:shape}, with $A^{kl}$ the matrix
$A\cdot(x^{j+2},w)^T(x^{j+2},w)$ and $L=(L^1,L^2)$. Then
\[
  \widehat\Phi:=\partial_kA^{kl}\partial_l+\bigl(L^k\partial_k+\tfrac12\partial_kL^k\bigr)+C
  +\kappa_{n,j}\,x^{2j+2}A,\qquad \kappa_{n,j}=\frac{3n^2+(n+1-j)(5n+1-j)}{4},
\]
lies in $A_2^4$ and $[\widehat\Phi_i,\widehat\Phi_{i'}]=\{\Phi_i,\Phi_{i'}\}$. Hence
$y_i\mapsto\widehat\Phi_i$ defines an injective endomorphism of $A_2$ after a linear change of
the generators. Moreover $\widehat\Phi=T_\theta(\widehat Y)$ with
$\theta=-\eta+\frac{n+1-j}{2}\frac{dx}{x}$. For $j=0$, $\kappa_{n,0}=(2n+1)(4n+1)/4$.
\end{theorem}
\begin{proof}
All coefficients of $\widehat\Phi$ are polynomials, so $\widehat\Phi\in A_2^4$; injectivity
follows from the simplicity of $A_2$. It remains to prove
$\widehat\Phi=T_\theta(\widehat Y)$; the commutators then follow from
Proposition~\ref{prop:frameq}.

Let $J=\tau_xc_q=-nx^{j-n-1}$ be the Jacobian of $(x,q)\mapsto(\tau,c)$ and
$\ell=\frac12d\log J=-\frac{n+1-j}{2}\frac{dx}x$, so that $\theta=-\eta-\ell$. Let
$F_0(x,q,p_0,z_0)=A^{kl}p_{0,k}p_{0,l}+L_0^kp_{0,k}+C_0$ be $y$ written in the coordinates
\eqref{eq:ref}; thus $\Phi(x,q,p,z)=F_0(x,q,p-\eta_1,z-\eta_2)$. By the proof of
Proposition~\ref{prop:frameq}, $\widehat Y-3\Lambda\gamma/(8\tau^3)$ has the form
$\partial_{u_\mu}a^{\mu\nu}\partial_{u_\nu}+(b^\mu\partial_{u_\mu}+\frac12\partial_{u_\mu}b^\mu)+c_0$
with $u=(\tau,c)$. In the coordinates $(x,q)$ one has
$\partial_{u_\mu}a^{\mu\nu}\partial_{u_\nu}=J^{-1}\partial_kJA^{kl}\partial_l$ and
$b^\mu\partial_{u_\mu}+\frac12\partial_{u_\mu}b^\mu
=L_0^k\partial_k+\frac12J^{-1}\partial_k(JL_0^k)$. The automorphism $T_{-\ell}$ (formally,
conjugation $M\mapsto J^{1/2}MJ^{-1/2}$) turns these into
\[
  (\partial_k+\ell_k)A^{kl}(\partial_l-\ell_l)
  =\partial_kA^{kl}\partial_l-\partial_k(A^{kl}\ell_l)-A^{kl}\ell_k\ell_l,
  \qquad L_0^k\partial_k+\tfrac12\partial_kL_0^k .
\]
Since $\Op(A^{kl}p_kp_l)=\partial_kA^{kl}\partial_l+\frac14\partial_k\partial_lA^{kl}$, this shows
\[
  T_{-\ell}(\widehat Y)=\Op(F_0)-\tfrac14\partial_k\partial_lA^{kl}+S,\qquad
  S=\frac{3\Lambda\gamma}{8\tau^3}-\partial_k(A^{kl}\ell_l)-A^{kl}\ell_k\ell_l .
\]
For symbols of degree at most two in the momenta, twists commute with Weyl quantization:
$T_{-\eta}\Op(F_0)=\Op(F_0(x,q,p-\eta_1,z-\eta_2))=\Op(\Phi)$. Hence
$T_\theta(\widehat Y)=\Op(\Phi)-\frac14\partial_k\partial_lA^{kl}+S
=\partial_kA^{kl}\partial_l+(L^k\partial_k+\frac12\partial_kL^k)+C+S$, and it remains to compute
the scalar $S$.
Its first term is $\frac{3n^2}{4}x^{2j+2}A$. Write $A=x^{3n-2-2j}h(c)$ and
$\mu=\frac{n+1-j}2$, so that $A^{kl}\ell_l=-\mu\,x^{j+1}A\cdot(x^{j+2},w)^k$. Then
\[
  \partial_x(x^{3n+1}h)+\partial_q(x^{3n-1-j}w\,h)=(3n+1-j)\,x^{3n}h ,
\]
because $\partial_qw=-jx^{j+1}$ and the terms with $h'$ cancel:
$x^{3n+1}c_x+x^{3n-1-j}w\,c_q=x^{3n-1}(x^2c_x+w)=0$. So
$-\partial_k(A^{kl}\ell_l)=\mu(3n+1-j)\,x^{2j+2}A$, and
$-A^{kl}\ell_k\ell_l=-\mu^2x^{2j+2}A$. The sum is
$\frac14\bigl(3n^2+2(n+1-j)(3n+1-j)-(n+1-j)^2\bigr)x^{2j+2}A=\kappa_{n,j}\,x^{2j+2}A$.
\end{proof}

\begin{theorem}[Non-surjectivity]\label{thm:B}
Assume \textup{(H)} and $n\ge2$. Then $x$ is not in the subalgebra generated by
$\widehat\Phi_0,\dots,\widehat\Phi_3$.
\end{theorem}
\begin{proof}
We may enlarge $K$ and assume that it contains a primitive $n$-th root of unity $\zeta$. The
automorphism $\sigma_0\colon x\mapsto\zeta x$,
$q\mapsto(\zeta x)^{-j}\bigl(c-\zeta^{-1}x^{-1}-R(\zeta x)\bigr)$ of
$K[x^{\pm1},q]$ fixes $\tau$ and $c$; it extends to an automorphism of $A_2[x^{-1}]$, the ring of
differential operators of $K[x^{\pm1},q]$, and this extension fixes $\partial_\tau$ and
$\partial_c$ (a derivation of $K[x^{\pm1},q]$ is determined by its values on $\tau$ and $c$,
because $K[x^{\pm1},q]$ is \'etale over $K[\tau^{\pm1},c]$), hence every element of $\mathcal D$. Put
$\sigma=T_\theta\circ\sigma_0\circ T_\theta^{-1}$. By Theorem~\ref{thm:A},
$\sigma(\widehat\Phi)=T_\theta\sigma_0(\widehat Y)=\widehat\Phi$, so the image of the
endomorphism is contained in the fixed ring of $\sigma$, while $\sigma(x)=\zeta x\ne x$.
\end{proof}
For even $n$ and $j=0$, the same formula with $\zeta=-1$ gives $x\mapsto-x$, $q\mapsto q+2/x$, the
involution used in \cite{Pe}; for $n=4$ it is the square of the $\sigma_0$ with $\zeta$ primitive.

\section{Existence}
Choose linear coordinates $y_0,\dots,y_3$ on $K^4$ and write
$\omega(\gamma(c),y)=\sum_iy_iv_i(c)$, $v_i\in K[c]$, and $\pi_{ii'}=\{y_i,y_{i'}\}$. (From here on
$y_0,\dots,y_3$ are these coordinates, and, except in Proposition~\ref{prop:cusp}, $n$ is tied to the curve by \eqref{eq:C1}.) Condition
\eqref{eq:leg} reads $\sum_{i<i'}\pi_{ii'}W(v_i,v_{i'})=0$ with $W(u,v)=uv'-u'v$.
\begin{equation}\label{eq:C1}
  \begin{gathered}
  n\ge3,\ j\ge0;\quad v_3,\ v_2,\ m\ \text{monic of degrees } n+2,\ n-j,\ n+1;\\
  0\le d_0=\deg v_0<d_1=\deg v_1<n-j,\qquad \Lambda\ne0 .
  \end{gathered}\tag{C1}
\end{equation}

\begin{lemma}\label{lem:type}
Under \eqref{eq:leg} and \eqref{eq:C1}: $\pi_{23}=\pi_{13}=0$, $\pi_{03}\pi_{12}\ne0$ and
$d_1=d_0+j+2$. In particular $n\ge2j+3$.
\end{lemma}
\begin{proof}
$W(v_2,v_3)$ has degree $2n+1-j$ with leading coefficient $j+2$, and the other Wronskians have
smaller degree; so $\pi_{23}=0$. Among the rest, $W(v_1,v_3)$ has degree $d_1+n+1$ with leading
coefficient $n+2-d_1\ne0$, larger than all others; so $\pi_{13}=0$. Nondegeneracy now means
$\pi_{03}\pi_{12}\ne0$. The degrees of $W(v_0,v_3)$ and $W(v_1,v_2)$ are $d_0+n+1$ and
$d_1+n-j-1$, with nonzero leading coefficients, and the remaining two are smaller than the
first; so $d_0+n+1=d_1+n-j-1$. Finally $d_0+j+2=d_1\le n-j-1$.
\end{proof}

Thus the degrees are $(d_0,\ d_0+j+2,\ n-j,\ n+2)$ with $0\le d_0\le n-2j-3$. For $n=3$ the only
possibility is $(0,2,3,5)$; for $n=4$: $(0,2,4,6)$ and $(1,3,4,6)$; for $n=5$: three with $j=0$
and $(0,3,4,7)$ with $j=1$.

\begin{theorem}[Existence]\label{thm:C}
If $(\gamma,m)$ satisfies \eqref{eq:leg}, \eqref{eq:C2} and \eqref{eq:C1}, then there is
$R\in K[x]$ of degree less than $j$, depending only on $v_3$ and $m$, such that
$(\gamma,m,n,j,R)$ satisfies \textup{(H)}. Moreover, the divisor $\{x=0\}$ of the source $\mathbb A^4$ is mapped by
$\Phi$ isomorphically onto the hyperplane $\{y_3=0\}$.
\end{theorem}
\begin{proof}
\emph{Step 1: a divisor at infinity.} Put $N=n+2$, $s=1/c$ and
$g_y(s)=s^Nf_y(1/s)=y_3\tilde v_3+y_2s^{j+2}\tilde v_2+y_1s^{N-d_1}\tilde v_1+y_0s^{N-d_0}\tilde v_0-s\tilde m$,
where $\tilde v_i(s)=s^{\deg v_i}v_i(1/s)$, $\tilde m(s)=s^{n+1}m(1/s)$, and
$\tilde v_3(0)=\tilde v_2(0)=\tilde m(0)=1$, $N-d_1\ge j+3$. Let
$\overline M=\{(s,y):g_y(s)=0\}$. Near $s=0$ the equation can be solved for $y_3$, so
$\overline M$ is smooth there with coordinates $(s,y_0,y_1,y_2)$, $y_3=s+O(s^2)$; the divisor
$\{s=0\}$ is $\{y_3=0\}=:H$, and $\overline M\to\mathbb A^4_y$ is \'etale along it. At a root,
$\tau=f_y'(c)=-s^{2-N}g_y'(s)=s^{-n}u$ with $u=-g_y'(s)$. Substituting $y_3$ one finds
\[
  u\equiv u_0(s)-(j+2)\,y_2\,s^{j+1}\pmod{s^{j+2}},\qquad
  u_0=\tilde m+s\tilde m'-s\tilde m\,\tilde v_3'/\tilde v_3\in K[[s]],\quad u_0(0)=1,
\]
so $u$ is a unit near $s=0$. In terms of $t=s/x$ the cover $x^n=\tau^{-1}$ is $t^n=u$, which is
\'etale near $s=0$ and splits into $n$ sheets over $\{s=0\}$. Let $D$ be the sheet
$\{s=0,\ t=1\}$ and $X=X^\circ\cup D$; it is an open subset of the normalization, in the
function field of $X^\circ$, of the closure of $M^\circ$ in $\mathbb P^1\times\mathbb A^4$. Thus
$X$ is smooth, $\Phi\colon X\to\mathbb A^4$ is \'etale, $D\cong H$ via $\Phi$ with coordinates
$(y_0,y_1,y_2)$, and $x=s/t$ is a local equation of $D$ with $y_3=x+O(x^2)$.

Let $t_0=u_0^{1/n}\in K[[s]]$ with $t_0(0)=1$. Along $D$ we have
$t\equiv t_0(s)\bigl(1-\frac{j+2}n\,y_2s^{j+1}\bigr)$ modulo $s^{j+2}$, hence
\[
  c-\frac1x=\frac{1-t}{s}\equiv\frac{1-t_0(s)}{s}+\frac{j+2}{n}\,y_2\,s^{j}\pmod{s^{j+1}} .
\]
Moreover $s=xt\equiv x\,t_0(s)$ modulo $x^{j+2}$, so $s\equiv\varsigma(x)$ modulo $x^{j+2}$ for a
power series $\varsigma\in xK[[x]]$ with constant coefficients, and
$(1-t_0(s))/s\equiv R(x)+\varkappa\,x^j$ modulo $x^{j+1}$ for a unique polynomial $R$ of degree
less than $j$ and a constant $\varkappa$, both determined by $u_0$. With this $R$ the function
$q=x^{-j}(c-1/x-R(x))$ of \eqref{eq:ref} is regular along $D$ and
\begin{equation}\label{eq:qD}
  q|_D=\tfrac{j+2}{n}\,y_2+\varkappa .
\end{equation}
For
$j=0$: $R=0$ and $\varkappa=(\tilde v_3'(0)-2\tilde m'(0))/n$.

\emph{Step 2: the Hamiltonian vector fields on $D$.} The form $\Phi^*\omega$ is regular and
nondegenerate on $X$. Let $\partial_1=\{\,\cdot\,,x\}$ and $\partial_2=\{\,\cdot\,,q\}$; on
$X^\circ$ they are $\partial/\partial p_0$ and $\partial/\partial z_0$, and their common kernel
in $\mathcal O(X^\circ)$ is $K[x^{\pm1},q]$. They are regular vector fields on $X$ that
annihilate $x$, hence tangent to $D$. On $D$ we have $dx=dy_3$ and, by \eqref{eq:qD},
$dq=\frac{j+2}n dy_2+q_1\,dy_3$ for a function $q_1$. By Lemma~\ref{lem:type},
\[
  \partial_1|_D=\pi_{03}\,\partial_{y_0},\qquad
  \partial_2|_D=\tfrac{j+2}n\pi_{12}\,\partial_{y_1}+h_D\,\partial_{y_0}
\]
for a function $h_D$ on $D$ (up to the signs fixed by the convention for $\pi_{ii'}$). Their common kernel in $\mathcal O(D)=K[y_0,y_1,y_2]$ is
$K[y_2]=K[q|_D]$.

\emph{Step 3: removing the poles.} As $X$ is normal, $\mathcal O(X)$ consists of the elements of
$\mathcal O(X^\circ)$ without pole along $D$. Suppose $p_0$ has a pole of order $k\ge1$ along
$D$. Then $G=x^kp_0\in\mathcal O(X)$, $G|_D\ne0$, $\partial_1G=x^k$ and $\partial_2G=0$; so
$G|_D$ is killed by $\partial_1|_D$ and $\partial_2|_D$ and $G|_D=g_0(q|_D)$ with $g_0\in K[T]$.
The function $p_0-x^{-k}g_0(q)\in\mathcal O(X^\circ)$ has a pole of order less than $k$ and the
same derivatives $\partial_1=1$, $\partial_2=0$. By induction there is $\eta_1\in K[x^{\pm1},q]$
with $p:=p_0+\eta_1\in\mathcal O(X)$; in the same way there is $\eta_2$ with
$z:=z_0+\eta_2\in\mathcal O(X)$. The function $\{p,z\}=\partial_x\eta_2-\partial_q\eta_1$ lies in
$K[x^{\pm1},q]\cap\mathcal O(X)$. An element $x^{-k}G(x,q)$ with $G\in K[x,q]$, $x\nmid G$ and
$k>0$ has a pole along $D$, because $G(0,q|_D)\ne0$; so $\{p,z\}\in K[x,q]$, and changing $\eta_1$
by a polynomial we get $\{p,z\}=0$.

\emph{Step 4: $\mathcal O(X)=K[x,q,p,z]$.} From $\partial_1p=1$, $\partial_2p=0$,
$\partial_1z=0$, $\partial_2z=1$ and Step 2, $z|_D=\frac{n}{(j+2)\pi_{12}}y_1+\psi_1(y_2)$ and
$p|_D=\pi_{03}^{-1}y_0+\psi_0(y_1,y_2)$. With \eqref{eq:qD}, $(q,z,p)|_D$ is a triangular
coordinate system of $D$. If $g\in\mathcal O(X)\subset K[x^{\pm1}][q,p,z]$ is written
$g=x^{-k}G$ with $G\in K[x,q,p,z]$, $x\nmid G$, and $k>0$, then
$G(0,q|_D,p|_D,z|_D)=0$, a contradiction. Hence $y_i\in\mathcal O(X)=K[x,q,p,z]$, which is
\textup{(H)}; and $D=\{x=0\}$. The restriction of $\Phi$ to $\{x=0\}$ is the isomorphism
$D\to H$ of Step 1, written in the coordinates $(q,p,z)|_D$.
\end{proof}

\begin{proposition}[The cusp is necessary]\label{prop:cusp}
Let $\gamma$, $m$ be as in \S\ref{sec:frame} and choose coordinates with $N=\deg v_3\ge2$,
$\deg v_2=N-1$, $\deg v_0,\deg v_1\le N-2$ and $\deg m\le N-1$. Let $n\ge1$ and let $X^\circ$ be
the cover $x^n=\tau^{-1}$ of $\{\tau\ne0\}\subset M^\circ$. Then there are no functions
$q,p,z\in\mathcal O(X^\circ)$ with $\mathcal O(X^\circ)=K[x^{\pm1},q,p,z]$,
$\Phi^*\omega=dp\wedge dx+dz\wedge dq$ and $y_0,\dots,y_3\in K[x,q,p,z]$. In particular
\textup{(H)} fails for every $j\ge0$ and $R$.
\end{proposition}
\begin{proof}
Suppose such $q,p,z$ exist and put $X=\operatorname{Spec}K[x,q,p,z]\supset X^\circ$ and
$D=\{x=0\}\cong\mathbb A^3$. The map $\Phi\colon X\to\mathbb A^4$ pulls the constant
nondegenerate form $\omega$ back to $dp\wedge dx+dz\wedge dq$, so its Jacobian determinant is a
nonzero constant and $\Phi$ is \'etale. Let $\operatorname{ord}_D$ be the valuation of $D$; for a function $g$ regular along $D$ write
$\bar g=g|_D$. Write $v_3=L_3c^N+e_3c^{N-1}+\dots$ and $v_2=L_2c^{N-1}+\dots$, let $\mu_0$ be the
coefficient of $c^{N-1}$ in $m$, and put $\beta(y_2)=L_2y_2-\mu_0$.

Since $\tau=x^{-n}$ we have $\operatorname{ord}_D(\tau)=-n$. As $\tau=f_y'(c)$ is a polynomial in $c$ and the
$y_i$, which are regular on $X$, $\operatorname{ord}_D(c)<0$; so $s=1/c$ satisfies $\operatorname{ord}_D(s)>0$. Dividing $f_y(c)=0$
by $c^{N-1}$ gives $L_3\,y_3c+e_3y_3+\beta(y_2)+s\,P=0$ with $P$ a polynomial in $s$ and the
$y_i$. Hence $\operatorname{ord}_D(y_3c)\ge0$, $\bar y_3=0$ on $D$ and $(y_3c)|_D=-\beta(\bar y_2)/L_3$. As $\Phi$ is
\'etale, $\Phi(D)\subset\{y_3=0\}$ has dimension $3$, so $\bar y_2$ is not constant.

Next, $c^{2-N}\tau=c^{2-N}f_y'(c)=NL_3\,y_3c+(N-1)\beta(y_2)+(N-1)e_3y_3+s\,P_1$ with $P_1$
polynomial in $s$ and the $y_i$, because $\deg v_0',\deg v_1'\le N-3$. Hence $c^{2-N}\tau$ lies in
the local ring $\mathcal O_{X,D}$ and restricts to $-N\beta(\bar y_2)+(N-1)\beta(\bar y_2)
=-\beta(\bar y_2)\ne0$ on $D$; it is a unit there. So $G=c^{N-2}/\tau\in\mathcal O_{X,D}$. On
$X^\circ$, $\tau$ is a unit and $c$ is regular, so $G\in\mathcal O(X^\circ)$; as $X$ is normal
and $X\setminus X^\circ=D$, $G\in\mathcal O(X)$. Now $\beta(\bar y_2)\cdot G|_D=-1$ in the
polynomial ring $\mathcal O(D)$, so $\beta(\bar y_2)$ is constant, and so is $\bar y_2$; a
contradiction. The last sentence of the proposition holds because in (H)
$\mathcal O(X^\circ)=K[x^{\pm1},q,p,z]$ (\S\ref{sec:frame}).
\end{proof}
Conditions \eqref{eq:leg}, \eqref{eq:C2} and $\Lambda\ne0$ are not used. In the parameter $s=1/c$
the branch at infinity of the closure of $\gamma$ in $\mathbb P^4$ has affine coordinates $s^N$ and
$s^{N-\deg v_i}$ ($i=0,1,2$), up to units. If $\deg v_0,\deg v_1<\deg v_2<N$, it is immersed
exactly when $\deg v_2=N-1$; under \eqref{eq:C1} its smallest exponent is $j+2\ge2$, so it is a
cusp. Together with Theorem~\ref{thm:C}: let $\gamma$ satisfy \eqref{eq:leg}, \eqref{eq:C2},
$\Lambda\ne0$ and $\deg v_0<\deg v_1<\deg v_2<\deg v_3=n+2$, and let $m$ be monic of degree $n+1$.
If $\deg v_2\le n$, then after rescaling $y_2$ and $y_3$ condition \eqref{eq:C1} holds with
$j=n-\deg v_2$ (the proof of Lemma~\ref{lem:type} does not use $n\ge3$, so $n\ge2j+3$ follows),
and (H) holds by Theorem~\ref{thm:C}; if $\deg v_2=n+1$, Darboux coordinates of the kind of (H)
do not exist. So in this class they exist if and only if the point at infinity is a cusp.

\begin{corollary}\label{cor:family}
For every $j\ge0$ and $n\ge2j+3$ there is an injective, non-surjective endomorphism of
$A_2(\mathbb Q)$ of the form of Theorem~\ref{thm:A}; all four images of the generators have order
two.
\end{corollary}
\begin{proof}
Take $v_0=1$, $v_1=c^{j+2}$, $v_2=c^{n-j}+c$,
$v_3=c^{n+2}-\frac{(j+1)(n+2)}{(j+3)(n-2j-2)}c^{j+3}$ and $m=c^{n+1}$. Then
$W(v_1,v_2)=(n-2j-2)c^{n+1}-(j+1)c^{j+2}$ and $v_3'=\frac{n+2}{n-2j-2}W(v_1,v_2)$, so
\eqref{eq:leg} holds with $\pi_{03}=1$, $\pi_{12}=-\frac{n+2}{n-2j-2}$ and the other
$\pi_{ii'}=0$. Condition \eqref{eq:C2} says that the vectors $(v_i(c))_i$ and $(v_i'(c))_i$ are
linearly independent for every $c$; since $v_0=1$ and $v_0'=0$, this holds if $v_1',v_2',v_3'$
have no common zero, and $v_1'=(j+2)c^{j+1}$, $v_2'=(n-j)c^{n-j-1}+1$ have none. Further
$\Lambda=\pi_{12}W(v_1',v_2')$ is a nonzero multiple of
$c^{j}\bigl((n-j)(n-2j-2)c^{n-j-1}-(j+1)\bigr)$, and \eqref{eq:C1} holds. Apply Theorems
\ref{thm:C}, \ref{thm:A} and \ref{thm:B}. The $v_i$ are linearly independent, so every nonzero
linear combination of the $\widehat\Phi_i$ has a nonzero term $\partial_kA^{kl}\partial_l$ and
has order two.
\end{proof}

\begin{remark}
Theorems \ref{thm:A} and \ref{thm:B} need only \textup{(H)}; by Lemma~\ref{lem:type} the
existence theorem needs $n\ge2j+3$, in particular $n\ge3$; by Proposition~\ref{prop:cusp} the
case $\deg v_2=n+1$, which would correspond to $j=-1$, is excluded. In the family of the corollary $R=0$,
because $u_0\equiv1$ modulo $s^{n-j-1}$ and $n-j-1\ge j+2$. For $j\ge2$ a general curve has
$R\ne0$; this case is covered by the proof of Theorem~\ref{thm:C} but by none of the examples
below (the example with $j=2$ in the table is a member of this family, so it has $R=0$). We do not claim that every endomorphism
of $A_2$ with images of order two is of this form.
\end{remark}

\section{Examples and checks}\label{sec:examples}
For the following curves a solution of (H) was computed (a linear system for $C$,
followed by one integration; $m$ is monic of degree $n+1$; for $j=0$ its lower
coefficients are free parameters in the computed solution spaces, and for $j\ge1$ the choice $R=0$
forces the coefficients of $c^n,\dots,c^{n-j+1}$ to vanish, in accordance with Theorem~\ref{thm:C}), the operators $\widehat\Phi$ of Theorem~\ref{thm:A} were formed, and
the six commutators were computed with exact rational arithmetic; all are scalars and the matrix
of commutators is nondegenerate.
\begin{center}
\begin{tabular}{cclc}
$n$ & $j$ & $v_0,v_1,v_2$ ($v_3$ determined by \eqref{eq:leg}) & $\kappa_{n,j}$\\\hline
$3$ & $0$ & $1,\ c^2,\ c^3+c$ & $91/4$\\
$4$ & $0$ & $1,\ c^2,\ c^4+c$ & $153/4$\\
$4$ & $0$ & $c,\ c^3+1,\ c^4+1$ & $153/4$\\
$5$ & $0$ & $1,\ c^2,\ c^5+c$ & $231/4$\\
$5$ & $0$ & $c,\ c^3+1,\ c^5+1$ & $231/4$\\
$6$ & $0$ & $1,\ c^2,\ c^6+c$ & $325/4$\\
$5$ & $1$ & $1,\ c^3+c,\ c^4+c^2$ & $50$\\
$5$ & $1$ & $1,\ c^3,\ c^4+c$ & $50$\\
$7$ & $2$ & $1,\ c^4,\ c^5+c$ & $351/4$
\end{tabular}
\end{center}
In all these examples $R=0$. For $n=3$ the automorphism $\sigma$ of Theorem~\ref{thm:B} was also constructed explicitly and
checked to fix the four operators. The example of \cite{Pe} has $n=4$, $j=0$ and degrees
$(1,3,4,6)$, as the third line; its classical part agrees with \eqref{eq:Psi} for a curve
$\gamma$ of degree $6$ (we checked this on the data published with \cite{Pe}), and the scalar
term of \cite[(12)]{Pe} has the constant $153/4=\kappa_{4,0}$.

Two kinds of systems were found unsolvable in the range of degrees that was tried: those of
monomial curves, which are not immersed at $c=0$, and that of the curve $1,\ c^3+c,\ c^4+c^2$ (seventh
line) with the coordinate $c=q+1/x$ in place of $c=xq+1/x$. A bounded search that finds no
solution does not prove that there is none. Scripts that reproduce the table, and their output, are at
\url{https://github.com/5124053z-pixel/legendrian-weyl-endomorphisms}.

\begin{remark}
We have not examined whether the endomorphisms obtained for different $n$, or for different
curves with the same $n$, are related by automorphisms of $A_2$, nor how they are related to
the example of \cite{Pe} beyond the statements above.
\end{remark}

\begin{remark}[Relation to tangent sweeps and to the endomorphisms of \cite{Ki,M1}]
The description of the source by a root of a polynomial and the derivative at the root is the
mechanism of the counterexamples to the Jacobian conjecture in dimension three and higher. In
Gallagher's family \cite{Ga} the fibre is the set of roots of
$f_{P,Q}(w)=R(w)-wP+cQ$ and the remaining coordinate is $\gamma=-f_{P,Q}'(w)/c$; Speyer
\cite{Sp} explained the underlying plane map $(w,\gamma)\mapsto(p(w)+\gamma,\ q(w)+\gamma w)$,
whose Jacobian determinant is $-\gamma$, as the sweep of the tangent lines of a plane curve; and
Gao \cite{Gao} developed this picture (the tangency polynomial $W$ with $W'=\gamma$, its
discriminant as the envelope) and extended it to higher dimensions. In these constructions the
ramification is removed from the affine source by a monomial twist with $C=\gamma x$. The map \eqref{eq:param} is
the analogous sweep for a Legendrian curve in a symplectic $4$-space, by the tangent lines
together with a transversal direction, and $x^n\tau=1$ plays the role of the twist. The
endomorphisms of \cite{Ki,M1} go back, through the Poisson map of Long \cite{Lo}, to the sweep of
a plane curve: in the notation of \cite{M2}, which differs from the present one, the classical
skeleton of \cite{M1} is a pair $p=s+c(w)$, $q=z+r(w,p)$ with $\{p,q\}=z$, and for
$F_{P,Q}(W)=g(P-c(W))-WQ+W\,r(W,P)$ one has $F_{p,q}(w)=0$ and $F_{p,q}'(w)=-z$. So in both
kinds of examples the source is described by a root and the derivative at the root: here the
derivative is $x^{-n}$ with $n\ge3$ and the family is linear in the target coordinates; there
the derivative is $-z$, a coordinate of the plane, and the family is not linear in $(P,Q)$. We do not have
a common theorem.
\end{remark}


\begin{thebibliography}{99}
\bibitem{Ga} A.~Gallagher, \emph{An infinite family of counterexamples to the Jacobian Conjecture
in dimension three: every generic fiber degree $n\ge3$ occurs}, preprint, 20 July 2026,
\href{https://doi.org/10.5281/zenodo.21479195}{doi:10.5281/zenodo.21479195}.
\bibitem{Gao} S.~Gao, \emph{Counterexamples to the Jacobian conjecture in dimensions greater than
two}, preprint, \href{https://arxiv.org/abs/2608.00222}{arXiv:2608.00222}.
\bibitem{Sp} D.~E.~Speyer, \emph{The geometry and structure of Gallagher's counterexamples to the
Jacobian conjecture}, note, 23 July 2026,
\url{https://sbseminar.wordpress.com/wp-content/uploads/2026/07/jacobiantangentsweep.pdf}.
\bibitem{Ki} D.~Kiselev, \emph{A proper self-embedding of the second Weyl algebra}, preprint,
6 December 2026, \href{https://doi.org/10.5281/zenodo.24897505}{doi:10.5281/zenodo.24897505}.
\bibitem{Lo} C.~D.~Long, \emph{An explicit counterexample to the rank-two Poisson conjecture},
preprint, \href{https://arxiv.org/abs/2608.23777}{arXiv:2608.23777}.
\bibitem{M1} A.~Maeda, \emph{Counterexamples to the Dixmier conjecture for the second Weyl
algebra of arbitrarily large index}, preprint, 19 December 2026, Hexagon 2612.04191,
\href{https://doi.org/10.5281/zenodo.25404464}{doi:10.5281/zenodo.25404464}.
\bibitem{M2} A.~Maeda, \emph{Polynomial maps of the plane whose Jacobian determinant is a
coordinate function}, preprint, version 2, 19 December 2026,
\href{https://doi.org/10.5281/zenodo.25407214}{doi:10.5281/zenodo.25407214}.
\bibitem{Pe} S.~Petkov, \emph{Minimal quadratic-momentum counterexamples to the two-dimensional
Dixmier conjecture, four-variable Jacobian conjecture, and Poisson conjecture with full Lean~4
kernel verification}, preprint, December 2026, Hexagon 2612.01605v1.
\end{thebibliography}
\end{document}